\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1.18in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.49,0.20,0.105}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={Two scales of selection in mechanical Hamilton-Jacobi equations},pdfauthor={Akram Younso (project director and contact)}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\KL}{\operatorname{KL}}
\newcommand{\Cl}{\operatorname{Clust}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\ee}{\mathrm e}
\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\newcommand{\E}{\mathcal E}
\newcommand{\V}{\mathcal V}

\newcommand{\OO}{O(h^\infty)}
\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries PDE AND SPECTRAL THEORY}
\par\vspace{11pt}
{\raggedright\noindent\color{ink}\fontsize{24}{28}\selectfont\bfseries
Two scales of selection in mechanical\\
Hamilton--Jacobi equations\par}
\vspace{9pt}
\noindent{\large\textbf{Akram Younso}}\quad{\small Project director and contact person}\\[2pt]
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\par\medskip
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\medskip
\noindent\textbf{Abstract.}
Consider a periodic potential with finitely many nondegenerate zero wells.
A vanishing viscosity $h$ and a vanishing discount $\lambda$ select a
spatial profile and a probability law. For subexponential discounts we
derive two formulas from the local linear Dirichlet ground energies.
The profile resolves differences of order $\lambda$. The masses resolve
differences of order $h\lambda$, with a determinant factor independent of
the positive power used to define the law. This yields sharp integer
differentiability thresholds for power discounts, including arbitrary ties.
For zero discount and discounts below every power, prescribing all Taylor
coefficients at the wells can leave the entire admissible family of joint
limits available to a single smooth potential. A relative Baire theorem
makes this precise. We also obtain all low-gap exponents from the limiting
profile and two crossover formulas for a double well at arbitrary discount.

\bigskip
\noindent{\bfseries\color{ink}A test case with equal harmonic energies}\par\smallskip
\noindent Suppose the first energy difference is $E_2-E_1\sim b h^2$,
$b>0$, and $\lambda=h^\alpha$. Write $D$ for the action distance between
the two centers and assume $D_1=D_2$ in the notation below. The profile is
normalized to have limiting minimum zero. The table gives the limiting
height at the second center and its mass for density proportional to
$\exp(-qz/h)$, $q>0$.
\par\medskip
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\hline
\rule{0pt}{15pt}Discount exponent & Height at well 2 & Mass at well 2\\[3pt]
\hline
\rule{0pt}{15pt}$0<\alpha<1$ & $0$ & $1/2$\\
$\alpha=1$ & $0$ & $1/(1+\ee^{qb})$\\
$1<\alpha<2$ & $0$ & $0$\\
$\alpha=2$ & $\min(b,D)$ & $0$\\
$\alpha>2$ & $D$ & $0$\\[3pt]
\hline
\end{tabular*}
\par\medskip
\noindent In the middle row the profile still vanishes at both wells
although only one carries limiting mass.
\newpage

\section{Main statements and context}\label{sec:intro}

On the flat torus consider the mechanical equation
\[
  \lambda w-h\Delta w+|\nabla w|^2=V .
\]
When $\lambda>0$, subtract from $w$ the lowest eigenvalue of $-h^2\Delta+V$
divided by $\lambda$. This gives the profile $z$ below. At zero discount
use the negative $h$-scaled logarithm of the positive ground state and
subtract its minimum. We ask which solutions of $|\nabla u|^2=V$ can arise
and which wells carry the probability densities proportional to
$\ee^{-qz/h}$.

\smallhead{Power discounts}
For $\lambda=h^\alpha$, all smooth potentials in this finite-well setting
have a uniform profile limit and weak mass limits. More precisely, for
integer $r\ge2$ the thresholds for convergence for every $C^r$ potential
are $r\ge2\alpha$ for profiles and $r\ge2(\alpha+1)$ for masses
(Corollary~\ref{cor:threshold}). Sections~\ref{sec:height} and
\ref{sec:mass} give formulas even for oscillating local energy differences.
Section~\ref{sec:sharp} tests the thresholds by prescribing a continuum of
oscillations.

\smallhead{Smaller discounts and the ground state}
For any fixed discount schedule smaller than all powers, including zero,
Theorem~\ref{thm:generic} identifies the generic joint cluster set within
a prescribed Taylor class. In the case of identical well data this set
contains every normalized distance envelope paired with any probability
law on its zero wells. For two such wells a single potential can realize
the full interval of tunneling exponents from zero to the action distance.
Theorem~\ref{thm:transition} gives a separate two-well rule at arbitrary
discount, even when it competes with the exponentially small spectral gap.

\smallhead{Context}
Liu, Tran and Yu \cite{LTY} construct a one-dimensional $C^3$ example of
nonselection at zero discount, answering a question of Jauslin, Kreiss
and Moser in that setting. Mitake, Ni and Tran \cite{MNT} treat simultaneous
discount and viscosity. Their results include the critical envelope,
selection in the supercritical regime under a unique lowest harmonic
energy, and a $C^2$ counterexample at supercritical powers. Our focus is
on resolving higher-order ties and distinguishing profile limits from
mass limits. The inputs include classical harmonic approximation and
local energy expansions \cite{Simon}, the sensitivity of tunneling to
small perturbations \cite{Flea}, and the relation between small spectral
values and the merging of sublevel components \cite{LNV}. We supply the
specific estimates used here.

\section{Normalization and possible limits}\label{sec:setup}

Use the flat torus $\T^d=\R^d/\mathbb Z^d$ with its probability volume.
Assume $V\in C^2$, $V\ge0$, with nonempty finite zero set
$Z=\{x_1,\ldots,x_m\}$ and all these minima nondegenerate. Write
\[
  A_i=(D^2V(x_i)/2)^{1/2},\qquad \kappa_i=\operatorname{tr} A_i,\qquad
  D_i=(\det A_i)^{-1/2}.
\]
Put $H_h=-h^2\Delta+V$ and let $E_0(h)$ be its lowest periodic eigenvalue.
For a positive discount $\lambda=\lambda(h)\to0$ let $w$ be the periodic solution of
\begin{equation}\label{eq:discount}
  \lambda w-h\Delta w+|\nabla w|^2=V .
\end{equation}
We use $z=w-E_0(h)/\lambda$, so
\begin{equation}\label{eq:normalized}
 \lambda z-h\Delta z+|\nabla z|^2=V-E_0(h).
\end{equation}
For $\lambda=0$ take $z=-h\log\psi$ up to a constant chosen so $\min z=0$,
where $\psi>0$ is the ground state of $H_h$. In either case define
\[
 \psi=\frac{\ee^{-z/h}}{\|\ee^{-z/h}\|_2},\qquad
 \rho_q=\frac{\psi^q\dd x}{\int\psi^q\dd x}\quad(q>0),\qquad
 (H_h-\lambda z)\psi=E_0(h)\psi .
\]
Thus $\rho_2$ is the ground-state law of the tilted operator and $\rho_1$
uses the convention in \cite{MNT}. The sign in the normalization follows
from the positive eigenvalue of $-h^2\Delta+V$.

For fixed $h,\lambda>0$, existence and uniqueness in \eqref{eq:discount}
also follow by setting $v=\ee^{-w/h}$. The equation
$H_hv+\lambda h v\log v=0$ has ordered positive constant barriers
$\ee^{-\max V/(\lambda h)}$ and $1$. On this order interval adding a large
constant times $v$ on both sides of $(-h^2\Delta+C)v=
(C-V)v-\lambda h v\log v$ makes the right side increasing. Iteration and
elliptic compactness yield a solution. The maximum principle applied to
differences of $w$ gives uniqueness and continuity in $V$ in the uniform
norm for fixed parameters. At zero discount the same continuity after
normalization follows by compactness, simplicity and positivity of the
principal eigenfunction. We use standard elliptic regularity for these
strictly positive functions at fixed $h$.

For the length density $\sqrt V$ write
\[
 d_V(x,y)=\inf_\gamma\int_0^1\sqrt{V(\gamma(t))}\,|\dot\gamma(t)|\dd t ,
 \qquad d_i(x)=d_V(x_i,x),
\]
where the infimum is over absolutely continuous paths from $x$ to $y$.
This is a metric since the zeros are isolated. It is the free-time action
distance for Lagrangian $|\dot\gamma|^2/4+V$ by the arithmetic-geometric
mean inequality and parametrization with speed $2\sqrt{V+\eta}$ followed by
$\eta\downarrow0$.

\begin{lem}[Compactness]\label{lem:limit}
Along any sequence $h\downarrow0$, with $\lambda\ge0$ tending to zero, the
normalized solutions are uniformly bounded and equi-Lipschitz. Every uniform
limit has the form
\begin{equation}\label{eq:envelope}
 u(x)=\min_i\{a_i+d_i(x)\},\qquad
 a_i=u(x_i),\quad \min_i a_i=0,\quad |a_i-a_j|\le d_i(x_j).
\end{equation}
Every limit of $\rho_q$ is supported on wells of zero height. These assertions
also hold if the potentials vary with $h$, tend to $V$ in $C^2$ and have the
same zero set.
\end{lem}
\begin{proof}
A localized test at radius $\sqrt h$ shows $0\le E_0(h)\le C h$.
For positive discount, the ground energy of $H_h-\lambda z$ equals that of
$H_h$ by positivity. Thus $\min z\le0\le\max z$. Also the equation at
extrema gives $-E_0\le\lambda z\le\max V-E_0$.
At a maximum of $P=|\nabla z|^2$,
\[
 0\ge \tfrac h2\Delta P
   =h|D^2z|^2+\nabla z\cdot(\lambda\nabla z+\nabla P-\nabla V),
 \qquad
 (P+\lambda z-V+E_0)^2\le d h\sqrt P\,\|\nabla V\|_\infty.
\]
This gives a uniform Lipschitz bound, and then a uniform bound after
normalization. In the undiscounted case the same estimates use $\min z=0$.
Moreover for $\lambda>0$ the Rayleigh inequality
$\langle H_h\psi,\psi\rangle\ge E_0$ gives $\int z\dd\rho_2\ge0$.
Along a uniformly convergent subsequence the exponential densities $\rho_q$
concentrate on the minimum set of the limit, by comparison with any fixed
open sublevel neighborhood. It follows that the limiting minimum is zero.

By viscosity stability the limit solves $|\nabla u|^2=V$. This also follows
by using smooth functions touching from above or below and passing to the
limit in \eqref{eq:normalized}. The subsolution bound gives
$u(x)-u(y)\le d_V(y,x)$, by mollifying the almost everywhere gradient
bound $|\nabla u|\le\sqrt V$ and integrating along paths. Here a Lipschitz
viscosity subsolution satisfies the gradient inequality at differentiability
points, by the usual first-order test argument. For the reverse inequality
let $v$ be the right side of \eqref{eq:envelope}. It is Lipschitz for
$d_V$ and agrees with $u$ on $Z$. On the complement of small open balls
about the wells, a smooth mollification of $(1-\theta)v$ for $0<\theta<1$
has squared gradient strictly less than $V$ for sufficiently small mollifier
radius. Subtract the positive part of its largest excess over $u$ on the
boundary. There is no positive interior maximum of the resulting function
minus $u$, by the supersolution test. Remove the mollification, shrink the
balls, then let $\theta\downarrow0$. This gives $v\le u$, proving the lemma.
\end{proof}

We will also use the following elementary facts. Distances $d_{V'}$ converge
uniformly to $d_V$ under the above $C^2$ perturbations. Indeed the common
zero set and vanishing gradients imply $|V'-V|\le o(1)V$ by Taylor's theorem
near the nondegenerate zeros and positivity elsewhere. Also, for normalized
$\psi$ one has $-h\log\psi=z-\min z+O(h|\log h|)$ uniformly, by integrating
on a ball of radius $h$ around a minimum and using the Lipschitz estimate.

\section{Local spectral data}\label{sec:local}

Choose small, fixed, disjoint open balls $B_i$ around the wells. Write $E_i(h)$
for the lowest Dirichlet eigenvalue of $H_h$ in $B_i$, and $\phi_i$ for its
positive unit $L^2$ eigenfunction. The ball sizes do not affect the results.

\begin{lem}\label{lem:local}
The following estimates hold, also along varying $C^2$ potentials as in
Lemma~\ref{lem:limit} (with limiting matrices $A_i$).
\begin{enumerate}
\item $E_i/h\to\kappa_i$. On rescaling $x=x_i+\sqrt h\,y$ the normalized
functions $h^{d/4}\phi_i(x_i+\sqrt h\,y)$ converge in $L^2(\R^d)$ to
\[
  G_i(y)=(\det A_i/\pi^d)^{1/4}\exp(-y\cdot A_i y/2).
\]
Here and below local functions are extended by zero. The same convergence
holds for any nonnegative normalized Dirichlet functions with energy
$E_i+o(h)$. The second Dirichlet eigenvalue is separated from $E_i$ by
at least $c h$.
\item For some $C,c>0$ the rescaled $\phi_i$ are bounded by $C\ee^{-c|y|^2}$.
For the global $\psi$ of Section~\ref{sec:setup} one has
\begin{equation}\label{eq:gauss}
   h^{d/4}\psi(x)\le C\exp(-c\,\dist(x,Z)^2/h).
\end{equation}
\item $0\le \min_i E_i-E_0\le C\exp(-c/h)$, and replacing a ball by a
smaller fixed concentric ball changes its local energy by at most
$C\exp(-c/h)$ (constants can change).
\end{enumerate}
\end{lem}
\begin{proof}
After rescaling, the local quadratic form divided by $h$ has kinetic
part $\int|\nabla v|^2$ and potential $V(x_i+\sqrt h\,y)/h\to |A_i y|^2$
locally uniformly. The latter is bounded below by $c|y|^2$ throughout the
rescaled ball. Bounded rescaled energy thus gives $L^2$ precompactness by
local Rellich compactness and the moment bound. Cutoff Gaussian tests give
the upper bound $\kappa_i$ and lower semicontinuity the matching lower
bound, since
\[
 \int (|\nabla v|^2+|A_i y|^2v^2)-\kappa_i\|v\|_2^2
       =\int|\nabla v+A_i y v|^2 .
\]
This proves the first assertion by uniqueness of the Gaussian, and a
second orthogonal normalized state with the same limiting energy is impossible.

For the Gaussian bound put $\tau=h\lambda/2$, and write
$\E(v)=\langle H_h v,v\rangle$ for the quadratic form. The global $\psi$
minimizes
\begin{equation}\label{eq:free}
  \mathcal F(v)=\E(v)+\tau\int v^2\log v^2,\qquad \|v\|_2=1 .
\end{equation}
Indeed $H_h\psi+\tau\log(\psi^2)\psi=F\psi$, where
$F=\mathcal F(\psi)$. The excess for a smooth competitor is
\[
 h^2\int\psi^2|\nabla(v/\psi)|^2
       +\tau\KL(v^2\dd x\Vert\psi^2\dd x)\ge0
\]
by integration by parts. The same identity holds for $H^1$ competitors by
approximation, using a Sobolev exponent greater than two for the entropy.
A fixed rescaled unit test in a ball of radius $\sqrt h$ shows
$F/h+(d\lambda/4)\log h\le C$.

In coordinates scaled by $\sqrt h$ the function $u=h^{d/4}\psi$ satisfies
\[
 -\Delta_y u+(V/h)u+\lambda u\log u
      =(F/h+(d\lambda/4)\log h)\,u .
\]
Thus $-\Delta_y u\le C(u+1)$. The local subsolution bound and the unit
rescaled $L^2$ norm give $u\le C'$ uniformly. Alternatively, $(u+1)
\exp(\sqrt C\,t)$ is subharmonic in one extra coordinate and the mean
value inequality on a unit ball gives the bound.

For small fixed $b>0$ use the periodic barrier in the original coordinates
\[
 P(x)=\sum_{i=1}^{m}\sum_{k\in\mathbb Z^d}
       \exp(-b|x-x_i-k|^2/h),
\]
with $r=\dist(x,Z)$, one has
$\ee^{-br^2/h}\le P\le C_b\ee^{-br^2/h}$, and the weighted average of
$|x-x_i-k|^2$ under these summands is at most $r^2+C_b h$.
Indeed after factoring out the nearest term, use
$t\ee^{-bt/h}\le C_b h\ee^{-bt/(2h)}$ for the squared-distance excess $t$
and sum the lattice tail uniformly for $h\le1$. Therefore
\[
  -h\Delta_x P/P+V/h+\lambda\log P
 \ge (c_0-4b^2-\lambda b)r^2/h-C_b ,
\]
using $V\ge c_0r^2$. Outside $r\le R\sqrt h$ this is strictly larger than
the right hand coefficient of the rescaled equation for small $b$ and
large $R$. Compare at a maximum of $u/P$, in the original coordinates.
If that ratio is at least one, then $\lambda\log u\ge\lambda\log P$ there.
The maximum must be in the inner region, where $u/P$ is bounded.
This proves \eqref{eq:gauss}. For $\phi_i$ use the same local bound
on bounded rescaled balls and the single Gaussian supersolution outside,
using the zero boundary condition and $\lambda=0$.

Finally take a smooth partition with $\sum_{i=0}^m\chi_i^2=1$, $\chi_i=1$
near $x_i$ and supported in $B_i$ for $i>0$, with $\chi_0$ away from $Z$.
Use the identity
\begin{equation}\label{eq:ims}
  \sum_i \E(\chi_i v)=\E(v)+h^2\int\sum_i|\nabla\chi_i|^2 v^2
\end{equation}
on the periodic linear ground state. The error is exponentially small by
\eqref{eq:gauss}, and the exterior piece has energy per unit mass bounded
away from zero. Testing with a local state gives the other inequality.
Cutting off $\phi_i$ in a smaller ball proves the last assertion by the
identity $\E(\chi\phi_i)=E_i\|\chi\phi_i\|_2^2+h^2\int|\nabla\chi|^2\phi_i^2$.
\end{proof}

\begin{lem}[Finite Taylor data]\label{lem:jets}
For an integer $r\ge2$ and a fixed $C^r$ potential,
\begin{equation}\label{eq:expansion}
 E_i(h)=\sum_{j=1}^{\lfloor r/2\rfloor} e_{ij} h^j+o(h^{r/2}),
 \qquad e_{i1}=\kappa_i .
\end{equation}
Each coefficient uses Taylor data only through degree $2j$.
\end{lem}
\begin{proof}
In rescaled coordinates set $t=\sqrt h$. The local operator divided by $h$
is the oscillator $L=-\Delta_y+|A_i y|^2$ plus
$\sum_{\ell=1}^{r-2} t^\ell P_{\ell+2}(y)$ and a remainder, where $P_j$
is the homogeneous Taylor term of degree $j$. Seek a quasimode
$G_i+\sum_{\ell=1}^{r-2}t^\ell v_\ell$ with
$\langle G_i,v_\ell\rangle=0$ and energy
$\kappa_i+\sum_{\ell=1}^{r-2}t^\ell b_\ell$.
At each order choose $b_\ell$ by projecting the equation on $G_i$ and
invert $L-\kappa_i$ on its orthogonal complement. Only polynomials times
$G_i$ occur, since the finite Hermite expansions are closed under polynomial
multiplication and this inversion. Parity gives $b_\ell=0$ at odd orders
and $v_\ell$ of parity $\ell$.

Cut off in a fixed ball in the original coordinates. Cutoff errors are
exponentially small in $1/h$. On a polynomial times $G_i$ the rescaled
Taylor remainder has $L^2$ norm $o(t^{r-2})$ by dominated convergence,
using the bound $C t^{r-2}|y|^r$ on its domain. The same estimate holds
for the residual of the quasimode. The spectral theorem and the gap of
Lemma~\ref{lem:local} identify the nearby eigenvalue as the first one.
Multiplying by $h$ proves the expansion.
\end{proof}

\section{Local energy differences and the profile}\label{sec:height}

Say the positive discount is subexponential if
\begin{equation}\label{eq:subexp}
 h\log(1/\lambda)\longrightarrow0.
\end{equation}
This includes every positive power of $h$. Write $E_*=\min_i E_i$,
$g_i(h)=E_i(h)-E_*(h)$.

\begin{thm}[Height formula]\label{thm:height}
Under \eqref{eq:subexp},
\begin{equation}\label{eq:height}
 \left\|z-\min_i\{g_i(h)/\lambda+d_i\}\right\|_\infty\longrightarrow0 .
\end{equation}
The formula also holds along $C^2$ perturbations as in Lemma~\ref{lem:limit},
using the current energies and distances.
\end{thm}

\begin{proof}
Pass to a subsequence where $z\to u$ uniformly and $g_i/\lambda\to
b_i\in[0,\infty]$ for every $i$. Use the notation of \eqref{eq:envelope}.
By Lemma~\ref{lem:local}, replacing $E_*$ by $E_0$ in these ratios does not
change any limit. Since the operator $H_h-\lambda z$ has lowest eigenvalue
$E_0$, the local test $\phi_i$ gives
\[
  \int z\phi_i^2\le (E_i-E_0)/\lambda .
\]
Therefore $a_i\le b_i$.

Call $i$ essential for this envelope if
\begin{equation}\label{eq:strict}
  a_i<a_j+d_j(x_i)\qquad\text{for all }j\ne i.
\end{equation}
Every nonessential term can be deleted. In fact equality with another term
at $x_i$ means that the latter dominates it everywhere by the triangle
inequality, and passing to that term strictly decreases the well height.
Iteration ends at an essential index.

At an essential index $u=a_i+d_i$ in a neighborhood of $x_i$. Choose a
cutoff $\chi$ supported in that neighborhood inside $B_i$, equal to one
near $x_i$. Its gradient support has $u\ge a_i+\eta$ for some $\eta>0$.
A smaller ball has $u\le a_i+\eta/4$. Thus
$\int|\nabla\chi|^2\psi^2/\|\chi\psi\|_2^2\le C\ee^{-c/h}$ by uniform
convergence, and the normalized cut-off mass concentrates at $x_i$.
The eigenfunction equation gives the opposite inequality
\begin{equation}\label{eq:localtest}
 E_i-E_0\le \lambda\,\frac{\int z\chi^2\psi^2}{\int\chi^2\psi^2}
                      +C\ee^{-c/h}.
\end{equation}
Division by $\lambda$ proves $b_i\le a_i$ at every essential index. Hence
$u=\min_i(b_i+d_i)$. At least one $b_i$ is zero, so divergent terms are
eventually irrelevant uniformly. Applying the same argument to every
subsequence proves the claim.
\end{proof}

\begin{cor}[Exclusion at smaller discounts]\label{cor:exclude}
Suppose $\lambda(h)\ge0$ is smaller than every power of $h$, allowing
$\lambda=0$. If $g_i(h)\ge c h^N$ for some $c>0$ and $N<\infty$ at all
small $h$, then $i$ is never essential for a limiting envelope.
Consequently any $C^\infty$ potential has all limiting profiles generated
by the wells with lexicographically minimal formal energy series.
\end{cor}
\begin{proof}
The undivided inequality \eqref{eq:localtest} is valid at an essential index
also for zero discount. It contradicts the asserted gap because $z$ is
bounded and $E_0\le E_*$. For smooth $V$ use the first unequal coefficient
in \eqref{eq:expansion}.
\end{proof}

\smallhead{Power discounts}
For $\lambda=h^\alpha$, $\alpha>0$, compare the lists
$(e_{ij}:1\le j<\alpha)$ lexicographically, retaining the minimizing indices.
If $\alpha$ is an integer, assign the retained indices the offsets
$e_{i\alpha}-\min_{\rm retained}e_{j\alpha}$, and otherwise assign zero.
Discard the other wells and take the minimum of the retained distances plus
their offsets. This is the uniform limit of $z$ whenever $V\in C^r$ for
an integer $r\ge\max(2,2\alpha)$, by \eqref{eq:expansion}--\eqref{eq:height}.
An empty comparison list retains every well. The distance envelope is
important even at ties. An assigned offset need not equal the limiting
value at that well if arrival from another well costs less.

\section{The finer scale for mass selection}\label{sec:mass}

\begin{thm}[Mass formula]\label{thm:mass}
Under \eqref{eq:subexp}, for every fixed $q>0$,
\begin{equation}\label{eq:weight}
 \rho_q-\sum_{i=1}^m
 \frac{D_i\exp(-q g_i(h)/(h\lambda))}
      {\sum_j D_j\exp(-q g_j(h)/(h\lambda))}
            \delta_{x_i}\ \rightharpoonup\ 0 .
\end{equation}
This holds also along the varying potentials of Lemma~\ref{lem:limit}.
The error is absolute in the weights. No relative error bound for
exponentially small masses is implied.
\end{thm}
\begin{proof}
As above $\tau=h\lambda/2$. Let $F_i$ be the infimum of \eqref{eq:free}
on the unit sphere of $H^1_0(B_i)$. We first show
\begin{equation}\label{eq:freei}
 F_i=E_i+\tau\left(-\tfrac d2\log h+S_i+o(1)\right),
 \qquad
 S_i=\int G_i^2\log G_i^2
       =\tfrac12\log\det A_i-\tfrac d2(1+\log\pi).
\end{equation}
Rescaling changes the entropy by $-(d/2)\log h$. In rescaled variables
Lemma~\ref{lem:local} gives entropy convergence for the linear ground
state by Gaussian domination and $L^2$ convergence. This gives the upper
bound. For the lower bound take nonnegative near-minimizers with error
$o(\tau)$ and rescaled functions $v$. Their rescaled energies $K_h$ are
bounded. Indeed $\int v^2\log v^2\ge-C-\int |y|^2v^2$ by relative entropy
against a Gaussian, and the moment is bounded by $C K_h$. After subtracting
the common logarithm and dividing by $h$, the entropy coefficient is
$\lambda/2\to0$, proving the bound and then $K_h=E_i/h+o(1)$.
Thus $v\to G_i$ in $L^2$. Entropy has liminf at least $S_i$ by lower
semicontinuity of relative entropy against a probability density proportional
to $\ee^{-|y|}$, since the bounded second moment ensures convergence of
the first moments. This proves \eqref{eq:freei}.

Now use the partition of \eqref{eq:ims} and write
$p_i=\|\chi_i\psi\|_2^2$. The exterior mass $p_0$ and all cutoff errors
are $O(\ee^{-c/h})$ by \eqref{eq:gauss}. For entropy one has
\[
  \int\psi^2\log\psi^2\ge
          \sum_{i=0}^m \int(\chi_i\psi)^2\log((\chi_i\psi)^2),
\]
since $\sum\chi_i^2\log\chi_i^2\le0$. The exterior entropy is at least
$p_0\log p_0$ by unit volume. With $P_i=p_i/(1-p_0)$ for $i>0$ it follows that
\begin{equation}\label{eq:freebound}
 F\ge\sum_{i=1}^m P_i(F_i+\tau\log P_i)-O(\ee^{-c'/h}).
\end{equation}
Here $F_i$ are bounded, and shrinking $c'>0$ absorbs the factor from
$p_0|\log p_0|$. Conversely for any probability vector $P$ use disjoint
local near-minimizers multiplied by $\sqrt{P_i}$ and sum. This gives exactly
the matching upper bound after taking the infimum over $P$. The discrete
objective exceeds its minimum by
$\tau\KL(P\Vert P^*)$, where $P_i^*\propto\exp(-F_i/\tau)$.
Since $\ee^{-c'/h}=o(\tau)$, Pinsker's inequality gives $P=P^*+o(1)$.
Equation \eqref{eq:freei} proves \eqref{eq:weight} for $q=2$.

We justify the conversion to arbitrary powers. The total linear energy
$\E(\psi)$ is at most $E_*+O(\tau)$, by the upper trial in a minimizing well
and the lower entropy bound
$\int\psi^2\log\psi^2\ge-(d/2)\log h-C$. For the latter, compare to the
normalized density proportional to $\exp(-\dist(x,Z)^2/h)$ and use
\eqref{eq:gauss}. Thus \eqref{eq:ims} implies
$\sum_{i>0}[\E(\chi_i\psi)-p_i E_i]=o(h)$, with nonnegative terms.
Pass to a subsequence where $p_i\to p_i^0$. In the local scaled coordinates,
$h^{d/4}\chi_i\psi\to\sqrt{p_i^0}\,G_i$ in $L^2$, including the case
$p_i^0=0$. Gaussian domination gives convergence of all positive power
integrals on sufficiently small balls. Outside the wells the integrals
are exponentially small. Therefore the relative masses for $\rho_q$ are
asymptotically proportional to
\[
   p_i^{q/2}\int G_i^q
   = C_{q,d}\,p_i^{q/2}(\det A_i)^{q/4-1/2}.
\]
Inserting the $q=2$ formula cancels the $q/4$ determinant exponent.
At least one weight is bounded below along a further subsequence, so
normalization is harmless. This proves the assertion.
\end{proof}

\smallhead{Power discounts}
For $\lambda=h^\alpha$ repeat the comparison of Section~\ref{sec:height}
with exponent $\alpha+1$ in place of $\alpha$. If the resulting offsets are
$b_i$ on the retained indices, then the limiting masses are proportional to
$D_i\ee^{-q b_i}$ on these indices and zero elsewhere. Integer regularity
$r\ge 2(\alpha+1)$ suffices. For example, at $1<\alpha<2$, two wells tied at
first order both generate the limiting profile, but only the smaller
second-order coefficient carries mass if these coefficients differ.

\smallhead{The normalizing constant}
The same proof determines the otherwise diverging additive term for
\eqref{eq:discount}. For positive $\lambda$, let $w_{\min}=\min w$.
Since $\ee^{-w/h}$ solves the nonlinear equation with zero eigenvalue,
$\ee^{-w/h}=\ee^{-F/(h\lambda)}\psi$. Thus
$w_{\min}=F/\lambda-h\log\|\psi\|_\infty$.
One has
$F=-\tau\log\sum_i\exp(-F_i/\tau)+O(\ee^{-c'/h})$ by
\eqref{eq:freebound}. This identity also explains why the free energies
are resolved at $\tau$, although the spatial profile is resolved at
$\lambda$.

\section{Sharp regularity and prescribed oscillations}\label{sec:sharp}

We show that the thresholds are sharp even on a circle. More generally one
can prescribe the full cluster set of the well offsets within a small cube.
Use $m\ge2$ distinct points on the circle, choose a smooth base potential
equal to $s^2$ in disjoint well coordinates $s=x-x_i$, and keep it positive
elsewhere. Fix a smooth cutoff $\chi$ equal to one near zero with support
inside the common quadratic region and inside $|s|<1/2$.

\begin{thm}\label{thm:sharp}
For $\gamma>1$ and any nonempty compact connected
$K\subset[0,L]^m$ with $L>0$ sufficiently small, there is a potential
$V$ with the above well locations and Hessians for which
\begin{equation}\label{eq:offsetcluster}
 \Cl_{h\downarrow0}\big((E_i(h)-h)/h^\gamma\big)_{i=1}^m=K .
\end{equation}
It belongs to every integer class $C^r$ with $r<2\gamma$.
If $2\gamma$ is not an integer it is also $C^{k,2\gamma-k}$ for
$k=\lfloor2\gamma\rfloor$. For $2\gamma=k$ integral it is $C^{k-1,1}$.
\end{thm}
\begin{proof}
Choose a smooth bounded curve $b:[0,\infty)\to[0,L]^m$ with bounded
derivatives of all orders, $b'(t)\to0$ and cluster set $K$.
For this take successive finite $1/j$-nets joined within $K$ by finite
$1/j$-chains (chain components are both relatively open and closed).
Visit the successive points using fixed smooth interpolation on unit
intervals with all positive-order endpoint derivatives zero. Step lengths
tend to zero, proving the assertions. Let
$M_\gamma=\int_{\R}|y|^{2\gamma}\pi^{-1/2}\ee^{-y^2}\dd y$.
Add to the potential near $x_i$ the term
\begin{equation}\label{eq:osc}
 \frac{\chi(s)}{M_\gamma}|s|^{2\gamma}
    b_i\big(\log(1/|s|)\big),
\end{equation}
set to zero at $s=0$. Derivatives of order $j$ away from zero are
$O(|s|^{2\gamma-j})$ near zero. This proves the claimed integer regularity.
For a fractional remainder $\theta\in(0,1)$ the next derivative is
$O(|s|^{\theta-1})$, giving $\theta$-Hölder continuity by integration.
The integer endpoint with one fewer derivative follows likewise.

Use the same small Dirichlet balls for the original and modified local
operators. Their unperturbed energies equal $h+O(\ee^{-c/h})$ by cutting
off the full-line Gaussian and using the full-line lower bound. Testing
each operator with the other's ground state bounds the energy shift between
the two expectations of \eqref{eq:osc}. In both, rescaling $s=\sqrt h\,y$,
dividing by $h^\gamma$ and using Lemma~\ref{lem:local} gives
\[
 b_i\big(\tfrac12\log(1/h)\big)+o(1).
\]
Indeed $b_i(t-\log |y|)-b_i(t)\to0$ for fixed nonzero $y$, and the Gaussian
bounds dominate the polynomial factor. This proves \eqref{eq:offsetcluster}.
\end{proof}

\begin{cor}[Integer differentiability thresholds]\label{cor:threshold}
Fix $\lambda=h^\alpha$, $\alpha>0$, and an integer $r\ge2$. Among
all $C^r$ potentials with a finite nonempty set of nondegenerate zero
minima on a torus, the following universal statements hold.
\begin{enumerate}
\item The normalized profile always converges if and only if $r\ge2\alpha$.
\item For every fixed $q>0$ the measure $\rho_q$ always converges if and
only if $r\ge2(\alpha+1)$.
\end{enumerate}
In the second failure regime the profile can still converge.
\end{cor}
\begin{proof}
The positive sides follow from Sections~\ref{sec:height} and \ref{sec:mass}.
For failure of profile convergence take $\gamma=\alpha>1$ in
Theorem~\ref{thm:sharp}, with $m=2$ and $K=\{(0,t):0\le t\le L\}$.
Choose $L$ smaller than the original distance between wells, a lower bound
for their distance after the nonnegative additions. The limiting height
at the second well then ranges over $[0,L]$. For failure of mass convergence
use $\gamma=\alpha+1$ and the same segment. Now both heights converge to
zero while the limiting second mass ranges over
$[1/(1+\ee^{qL}),1/2]$. In higher dimension add an independent smooth
one-well potential in the remaining coordinates. The discounted equation
separates additively, the linear ground energy adds, and the normalized
densities are products.
\end{proof}

For general $K$ in \eqref{eq:offsetcluster}, the profile limits at
$\alpha=\gamma$ are precisely the envelopes with offsets
$b_i-\min_j b_j$ for $b\in K$. At $\alpha=\gamma-1$ the mass limits are the
normalized exponentials of $-qb_i$. There is no assertion that these two
images are parametrized independently for a single discount.

\section{Complete accumulation below every power}\label{sec:inverse}

Here $V$ is smooth. Fix the points $x_i$ and prescribe all Taylor derivatives
at these points, including value zero, zero gradient and positive definite
Hessians. Assume the class $\V$ of smooth potentials with these data and no
other zeros, positive off $Z$, is nonempty. Give it its relative $C^\infty$
topology. It is a Baire space, being a countable intersection of open positivity
conditions off $Z$ inside the closed affine space of prescribed derivatives.
The formal local energy series in Lemma~\ref{lem:jets} are fixed in the
class. Let $J$ be the set of indices tied for their lexicographic minimum.

Take any one fixed schedule
\begin{equation}\label{eq:flat}
 \lambda(h)\ge0,\qquad \lambda(h)=o(h^N)\quad\text{for every }N>0.
\end{equation}
This includes no discount at all. For $V\in\V$, define $\mathcal A(V)$
to consist of all pairs
\begin{equation}\label{eq:allpairs}
 \left(\min_{i\in J}\{a_i+d_i\},\ \sum_{i\in J}p_i\delta_{x_i}\right)
\end{equation}
where $\min_{i\in J}a_i=0$, $|a_i-a_j|\le d_i(x_j)$ for $i,j\in J$,
$p$ is a probability vector, and $p_i=0$ if $a_i>0$.

\begin{thm}[Full joint accumulation]\label{thm:generic}
For every $V\in\V$ the joint cluster set of $(z,\rho_2)$ is contained in
$\mathcal A(V)$. For a residual subset of $\V$ it equals $\mathcal A(V)$.
The same is true along any one prescribed sequence $h_n\downarrow0$, and one
can impose countably many schedules and sequences simultaneously.
\end{thm}

For example, prescribe identical Taylor data at two or more wells. For
a residual set \emph{in that class}, every normalized distance envelope
occurs, and every distribution on its zero wells occurs simultaneously
with it. The conclusion persists on restriction to a nonempty open
subclass of Morse functions. It is a relative genericity assertion.
For unconstrained potentials a strict first-order energy minimum already
forces convergence.

\subsection{Inverting a positive ground state}

We first prove the density assertion needed for the theorem. Fix $V\in\V$
and one target \eqref{eq:allpairs} with
\begin{equation}\label{eq:strictJ}
 |a_i-a_j|<d_i(x_j)\qquad (i\ne j,\ i,j\in J).
\end{equation}
We will find $V_h\in\V$ converging to $V$ in $C^\infty$ such that at the
specified parameters $h,\lambda(h)$ the solution and law for $V_h$ tend
to this target. The last subsection converts these varying potentials
to a single fixed potential.

For each $i\in J$, fill the other tied wells by adding nonnegative smooth
bumps $B_{ij}$ supported near $x_j$ and positive there for $j\in J\setminus
\{i\}$. Write $V^{(i)}=V+\sum_{j\ne i,\,j\in J}B_{ij}$.
Choose the neighborhoods pairwise disjoint and so small that throughout
the one at $x_j$,
\begin{equation}\label{eq:margin}
  a_i+d_i(x)\ge a_j+d_j(x)+4\eta\quad(i\ne j,\ i,j\in J)
\end{equation}
for some $\eta>0$. We also require the local straight segment from $x_j$
to $x$ to have $V$-length at most $\eta$ there. This can be done by first
choosing $\eta$ from the strict gaps at the centers and then shrinking.
For $|J|=1$ the theorem follows directly from Corollary~\ref{cor:exclude}
and Lemma~\ref{lem:limit}, so assume $|J|>1$.

Let $\phi^{(i)}$ be the positive unit periodic ground state of
$-h^2\Delta+V^{(i)}$ with eigenvalue $e_i(h)$. Only $i$ is formally minimal
for this filled problem. Lemma~\ref{lem:local}, Lemma~\ref{lem:jets} and
Corollary~\ref{cor:exclude} at zero discount imply
\begin{equation}\label{eq:fill}
 e_i(h)-e_j(h)=\OO,\qquad
  -h\log\phi^{(i)}(x)\to d_{V^{(i)}}(x_i,x)\quad\text{uniformly}.
\end{equation}
Here $\OO$ means bounded by $C_N h^N$ for every $N$. The distance in
\eqref{eq:fill} is at least $d_i(x)$, and for $i=j$ the distance from
$x_j$ is at most $\eta$ on its own neighborhood, by the straight segment.
The laws $(\phi^{(i)})^2\dd x$ converge to $\delta_{x_i}$.

Choose
\[
 t_i=
 \begin{cases}
  \sqrt{p_i} & p_i>0,\\
  h\,\ee^{-a_i/h} & p_i=0,
 \end{cases}
 \qquad
 \Phi=\sum_{i\in J} t_i\phi^{(i)},\qquad
 \omega_i=t_i\phi^{(i)}/\Phi .
\]
Distinct normalized ground states here have inner products tending to zero
by their disjoint concentration points and Cauchy--Schwarz. Therefore
$\|\Phi\|_2\to1$ and $\Phi^2\dd x$ has the required limiting masses.
The functions $-h\log\Phi$ are bounded, with limiting values $a_i$ on
$x_i$ for $i\in J$, by the strict inequalities. In the neighborhood of
$x_j$, \eqref{eq:margin}--\eqref{eq:fill} give $\omega_i\le\ee^{-\eta/h}$
for $i\ne j$ and all small $h$.

Write $E=e_{i_0}(h)$ for any one $i_0\in J$. Define an auxiliary potential
\begin{equation}\label{eq:inversion}
 \widehat V= E+h^2\Delta\Phi/\Phi-\lambda h\log\Phi
    = V+\sum_i\omega_i\left(E-e_i(h)+V^{(i)}-V\right)
                    -\lambda h\log\Phi .
\end{equation}
This is $V+\OO$ in every fixed $C^k$ norm. To justify division by small
values of $\Phi$, use the scale $x=x_0+h y$ in the linear equations.
The coefficients and all derivatives on fixed rescaled balls are uniformly
bounded. The positive solutions satisfy
$|\partial^k\phi^{(i)}|\le C_k h^{-k}\phi^{(i)}$ by the interior Harnack
inequality and elliptic derivative estimates. The same bounds hold for
$\Phi$, and $|\partial^k\omega_i|\le C_k h^{-k}\omega_i$ by differentiation.
Together with the exponential suppression on the bump supports, boundedness
of $h\log\Phi$ and \eqref{eq:flat}, this proves the estimate.

\subsection{Restoring every prescribed derivative}
Although \eqref{eq:inversion} is close to $V$, its values and derivatives
at the centers need not be exactly correct. We repair this at \emph{all}
centers, including the ones outside $J$.

Fix a center $x_j$ and set $P(y)=\Phi(x_j+h y)/\Phi(x_j)$ on $|y|\le3$.
It is bounded above and below by positive constants there, with all
derivatives bounded, by the same local estimates. Seek $Q=P$ on the
boundary and solving inside
\begin{equation}\label{eq:patch}
  -\Delta_y Q + b(y) Q+\lambda h Q\log Q=0,\qquad
  b(y)=V(x_j+h y)-E+\lambda h\log\Phi(x_j).
\end{equation}
The coefficient $b$ tends to zero smoothly. The residual at $P$ is
$(V-\widehat V)(x_j+h y)P(y)=\OO$ smoothly.

Here are details of the small correction. In $C^{2,\theta}$ with a fixed
$0<\theta<1$ and zero boundary values for $R=Q-P$, apply the Dirichlet
inverse of $-\Delta$ to the equation for $R$. The right side consists of
minus the residual, $-bR$, and
$-\lambda h[(P+R)\log(P+R)-P\log P]$. On a fixed small ball preserving the
positive lower bound, the last difference is uniformly Lipschitz from
$C^{2,\theta}$ to $C^{0,\theta}$. Schauder's estimate gives a contraction
with constant below $1/2$ for small $h$, so $R=\OO$ in $C^{2,\theta}$.
Interior estimates applied successively to the difference equation give
$R=\OO$ in every $C^k$ norm on $|y|\le2$.

Choose a fixed smooth cutoff $\xi$ equal to one for $|y|\le1$ and supported
in $|y|<2$. Replace $\Phi(x_j+h y)$ by $\Phi(x_j)(P(y)+\xi(y)R(y))$,
making these changes in disjoint balls, and call the result $\Psi$.
The ratio $\Psi/\Phi$ is $1+\OO$ in every $C^k$ norm, since each spatial
differentiation loses at most a fixed power of $h$. Define
\[
 V_h= E+h^2\Delta\Psi/\Psi-\lambda h\log\Psi .
\]
It equals $V$ on every radius-$h$ ball by \eqref{eq:patch}, and
$V_h-V=\OO$ in every $C^k$ norm by \eqref{eq:inversion} and the derivative
bounds on the ratio. Positivity away from $Z$ follows from the uniform
quadratic lower bound near the wells and $C^2$ closeness with unchanged
values and first derivatives there. In particular $V_h\in\V$.

By construction $-h\log\Psi$ solves \eqref{eq:normalized} with $E$ in place
of $E_0(V_h)$. At zero discount positivity makes it the ground state
transform. At positive discount the actual normalized solution differs
by an additive constant. In both cases that constant tends to zero, since
the minimum of $-h\log\Psi$ tends to zero by \eqref{eq:fill} and the minimum
of the normalized solution tends to zero by Lemma~\ref{lem:limit}. Its
values on the tied wells tend to $a_i$. For indices outside $J$ a strict
gap of finite order persists for $V_h$, since the changes of the energies
are at most $\|V_h-V\|_\infty=\OO$. The undivided local estimate
\eqref{eq:localtest} excludes all those indices from being essential.
Consequently the uniform limit is exactly the required envelope.
Normalization of $\Psi^2$ gives the desired limiting measure.

\subsection{Returning to a single potential}
\begin{proof}[Proof of Theorem~\ref{thm:generic}]
The inclusion follows from Lemma~\ref{lem:limit} and
Corollary~\ref{cor:exclude}. A zero-height well is automatically essential.
For the reverse inclusion take nonnegative rational heights and rational
probabilities as in \eqref{eq:allpairs}, retaining the zero-minimum and support
conditions but testing the distance constraints separately.
For each such pair of vectors and integer $n\ge1$ require either
\begin{enumerate}
\item some $i\ne j$ satisfies
$d_i(x_j)-|a_i-a_j|<1/n$, or
\item at a permitted $h<1/n$, the solution and normalized squared law are within
$1/n$ of the target in uniform plus bounded Lipschitz distance.
\end{enumerate}
This is open by continuity at fixed parameters and continuity of distances.
It is dense because if the first alternative fails, the target is strict
and the construction gives the second alternative arbitrarily close to
the initial potential. The argument works along any specified sequence.
Intersect these countably many open dense sets. Each strictly feasible
rational target then occurs in the cluster set since the first alternative
eventually fails. All feasible targets are limits of these: slightly contract
the heights towards zero, then approximate by rationals keeping the zero
coordinates zero and approximating probabilities on their allowed support.
The cluster set is closed, which gives the claim.
\end{proof}

\smallhead{An explicit class}
On $\T^d$ fix the Taylor data of
$\sin^2(m\pi x_1)+\sum_{j=2}^d\sin^2(\pi x_j)$ at its $m$ zero minima.
This is a nonempty class with identical jets in translated coordinates
and contains a Morse potential. At $\lambda=0$ the theorem gives one fixed
smooth potential for which the weak cluster set of squared ground states
is the full simplex on the wells. At the same time the normalized log
ground states attain every allowed envelope. Thus even complete Taylor
data can fail to predict a single semiclassical limit.

\section{Which tunneling exponents occur?}\label{sec:gap}

Write $\Lambda_0=E_0<\Lambda_1\le\Lambda_2\le\cdots$ for the
periodic eigenvalues of $H_h$, counting multiplicities, and
$\delta_k(h)=\Lambda_k-\Lambda_0$ for $k\ge1$. We use a degree-zero
version of the relation between persistence and exponentially small Witten
eigenvalues \cite{LNV}. A proof is included to handle directly the varying
log ground state and its possibly nonsmooth limit.

Use zero discount and a sequence along which the profile converges to $u$.
Order the centers so that $a_i=u(x_i)$ is nondecreasing, breaking ties
arbitrarily. For $i>1$ let
\[
  \ell_i=\min_{j<i}\ \inf_{\gamma:x_i\to x_j}
                         \max_{x\in\gamma}u(x)-a_i
\]
where the infimum is over continuous paths. Thus a well born at level $a_i$
merges into an earlier component at height $a_i+\ell_i$. Write $L_1\ge
\cdots\ge L_{m-1}$ for these lengths in decreasing order, padding with
zeros forever.

\begin{thm}\label{thm:gap}
Along the specified sequence, for every fixed $k\ge1$,
\begin{equation}\label{eq:tunnel}
  -h\log\delta_k(h)\longrightarrow 2 L_k .
\end{equation}
The lengths can be computed on a complete graph on the centers, with
edge levels $(a_i+a_j+d_i(x_j))/2$, by minimizing the highest edge level
over connecting paths.
\end{thm}

\begin{proof}
The sublevel $\{u<t\}$ is the union of open $d_V$-balls about $x_i$ of
radii $t-a_i$ for $a_i<t$. These balls are path connected by the length
definition. Two such balls intersect precisely when the center distance
is less than the sum of radii, by using a path of almost minimal length.
This proves the graph description, including the case of ties by passage
to infima.

The ground state transform and the variational principle express the
$\delta_k$ as the successive positive variational eigenvalues of
\[
 \frac{h^2\int|\nabla v|^2\ee^{-2z/h}}{\int v^2\ee^{-2z/h}} .
\]
Replacing $z$ by $u$ changes each eigenvalue by factors between
$\exp(\pm4\|z-u\|_\infty/h)$, which does not affect the logarithmic limits.

Fix $r>0$ and mark the first center and those with $\ell_i>r$.
Let $N_r$ be the number marked. Pick $r'>r$ strictly below every finite
marked lifetime. For each marked center take the component of
$\{u<a_i+r'\}$ containing it. These components are disjoint. Indeed, an
intersection would connect the later center to the earlier one below its
merging height. In each component use a Lipschitz test equal to one for
$u\le a_i+r$, decreasing linearly in $u$ to zero at $a_i+r'$ and extended
by zero. It has bounded gradient supported at $u\ge a_i+r$. Its denominator
is bounded below by $c_\eta\exp(-2(a_i+\eta)/h)$ using a small ball about
the center, for every small $\eta>0$. The disjoint tests give, if $N_r>1$,
\[
   \delta_{N_r-1}\le C_\eta h^2\exp(-2(r-\eta)/h)
\]
for the quotient with weight $\ee^{-2u/h}$.

Conversely every point $x$ can be joined to a marked center by a path at
height at most $u(x)+r+\eta$. First reach a center attaining the envelope,
following a path of almost minimal length in reverse. If it is unmarked,
move to an earlier one at height at most $a_i+r+\eta$ and iterate.
Heights of successive centers do not increase. Around each marked center
fix a small ball on which $u$ oscillates by less than $\eta$. Impose the
$N_r$ linear constraints that the unweighted averages of $v$ on these
balls vanish. Then
\[
 \int v^2\ee^{-2u/h}\le
 C_\eta\exp(2(r+4\eta)/h)\int|\nabla v|^2\ee^{-2u/h}.
\]
Indeed cover a path from $x$ by a finite chain of overlapping balls of
oscillation below $\eta$, ending at the chosen center ball. On the first
ball the unweighted integral of $v^2$ is bounded by a constant times the
gradient integral on the chain. This follows by the ball Poincaré
inequality, comparing adjacent means on their positive-volume intersections.
The maximum $u$ on the chain minus the minimum on the first ball is at most
$r+4\eta$. Inserting the weights proves the local bound. Select finitely
many first balls to cover the torus and sum. Min--max gives the corresponding
lower bound on $\delta_{N_r}$. Letting $\eta\downarrow0$ and varying $r$
proves \eqref{eq:tunnel} at positive lengths. For zero lengths also use
$\Lambda_k=O_k(h)$ from $k+1$ independent localized tests at scale
$\sqrt h$.
\end{proof}

\begin{cor}[A full interval of tunneling exponents]\label{cor:double}
For two wells at distance $D=d_V(x_1,x_2)$ every limiting pair of heights
at zero discount gives
\[
 -h\log(\Lambda_1-\Lambda_0)\longrightarrow D-|a_1-a_2|
\]
along the same sequence. In the tied two-well class of
Theorem~\ref{thm:generic}, a residual set of \emph{fixed smooth potentials}
has the entire interval $[0,D]$ as the cluster set of this exponent.
\end{cor}
\begin{proof}
The sole edge has level $(a_1+a_2+D)/2$. Subtract the higher birth level,
double, and use Theorems~\ref{thm:gap} and \ref{thm:generic}.
\end{proof}

Thus equality of all local Taylor coefficients can coexist with complete
variation in the exponential rate of the gap. A subsequence with exponent
zero need not have a gap of polynomial size.

\section{Two wells at arbitrary discount}\label{sec:transition}

Assume $m=2$, $\kappa_1=\kappa_2$, $V\in C^2$. No restriction on the
decay of the positive discount $\lambda(h)\to0$ is imposed. Write
$\delta=\delta_1(h)$, let $u_h$ be the normalized profile at zero discount
and let $z_h$ be the discounted profile. Let $\phi$ be the positive
normalized linear ground state, and put $r_i=\int_{B_i}\phi^2$ divided by
the sum of the two such integrals. These $r_i$ are functions of $h$.
Recall $\tau=h\lambda/2$.

\begin{thm}[Two crossover laws]\label{thm:transition}
With this notation,
\begin{align}
 z_h(x)&=\min_{i=1,2}\{\min(u_h(x_i),\delta/\lambda)+d_i(x)\}+o(1)
                                  \quad\text{uniformly},\label{eq:clip}\\
 \rho_2&=p_h\delta_{x_1}+(1-p_h)\delta_{x_2}+o(1)
                                  \quad\text{weakly},\label{eq:masscross}
\end{align}
where $p_h$ uniquely minimizes, for $0\le p\le1$,
\begin{equation}\label{eq:twostate}
 \frac{\delta}{\tau}\big(\sqrt{r_2 p}-\sqrt{r_1(1-p)}\big)^2
    + p\log(p/D_1)+(1-p)\log((1-p)/D_2).
\end{equation}
The entropy terms use $0\log0=0$.
\end{thm}

\begin{proof}
\emph{The two low states.}
Min--max with the two local tests gives $\Lambda_1\le h\kappa_1+o(h)$,
so $\delta=o(h)$. Any unit vector with energy $h\kappa_1+o(h)$ is, to
$o(1)$ in $L^2$, a linear combination of the two local ground states.
Indeed \eqref{eq:ims} gives $o(h)$ excess in the two local forms and
$o(1)$ exterior mass by positivity away from the wells. Apply the local
gap of Lemma~\ref{lem:local} to each piece and use concentration near the
centers to remove the cutoffs. The statement holds for signed functions
by orthogonal projection. It also shows $\Lambda_2-E_0\ge c h$ for
small $h$ by dimension. In particular the first two eigenfunctions span
a space whose orthogonal projection onto the two local states is an
isomorphism with singular values $1+o(1)$.

\emph{The heights.}
Subtracting \eqref{eq:normalized} at the two discounts and evaluating at
a maximum of $z_h-u_h$ gives $z_h\le u_h$, since $u_h\ge0$. Along a
subsequence write $u_h\to u$, $z_h\to z$ and
$\delta/\lambda\to L\in[0,\infty]$. Relabel so $u(x_1)=0$, $u(x_2)=a$,
and put $D=d_1(x_2)$. Then $z(x_1)=0$ and $0\le b=z(x_2)\le a\le D$.
Use a unit vector in the first two eigenspaces of $H_h$ with zero projection
on the first local state. Its mass tends to the second well. Since
$H_h-\lambda z_h\ge E_0$ in quadratic form, we get $b\le L$.

If $b<a$, choose
\[
  (D-a)/2<R_1<R_2<(D-b)/2.
\]
Use a Lipschitz cutoff $\chi$ equal to one for $d_2\le R_1$ and zero for
$d_2\ge R_2$, linear between these levels. Throughout its support
$z=b+d_2$ by the triangle inequality. Hence $v=\chi\psi/\|\chi\psi\|_2$
concentrates at $x_2$, where $\psi$ is the discounted state. Since $a>0$,
$\phi^2$ concentrates at $x_1$, so $\langle v,\phi\rangle=o(1)$.
Test with $v$ and use the exact cutoff identity for $H_h-\lambda z_h$:
\[
  \delta(1-o(1))\le \E(v)-E_0
    \le \lambda(b+o(1))+\exp((-2R_1+o(1))/h).
\]
The last exponent follows by evaluating the mass at the gradient support
against that on a small ball about $x_2$, then shrinking the ball.
By Corollary~\ref{cor:double} the error is $o(\delta)$. Thus $L\le b$ if
$b<a$. In all cases $b=\min(a,L)$, proving \eqref{eq:clip}.

\emph{The masses.}
Let $\phi'$ be a real unit first excited state orthogonal to $\phi$.
Use the local coordinates given by projections on $\phi_1,\phi_2$.
The coordinates of $\phi$ are $(\sqrt{r_1},\sqrt{r_2})+o(1)$, and after
a choice of sign those of $\phi'$ are $(\sqrt{r_2},-\sqrt{r_1})+o(1)$.
For a real unit vector in their span whose squared local masses tend to
$p,1-p$, one has
\begin{equation}\label{eq:enttwostate}
  \int v^2\log v^2+\tfrac d2\log h
     =p\log p+(1-p)\log(1-p)+p S_1+(1-p) S_2+o(1).
\end{equation}
Indeed local rescalings converge in $L^2$ to the corresponding signed
Gaussian multiples along sign-convergent subsequences, and the same
Gaussian bounds used for Lemma~\ref{lem:local} apply to the absolute
values of linear eigenfunctions of energy $O(h)$. To see this, on the
sets of fixed sign compare $\pm v$ with the positive Gaussian barrier,
and use $-\Delta |v|\le C |v|$ distributionally after rescaling, obtained
by regularizing the absolute value. Thus rescaled entropy integrals converge
by domination. The formula also holds for $\psi$ by \eqref{eq:gauss} and
$\E(\psi)\le E_0+O(\tau)$, the latter by testing \eqref{eq:free} with
$\phi$ and using the lower entropy estimate of Section~\ref{sec:mass}.
These bounds do not require \eqref{eq:subexp}.

Take subsequences where $\delta/\tau$ and $r_i$ have limits. If
$\delta/\tau\to\infty$, the bound on $\E(\psi)$ and positivity imply
$\|\psi-\phi\|_2\to0$, and minimization of \eqref{eq:twostate} likewise
forces $p_h-r_1\to0$. Otherwise let the ratio have finite limit and let
the first squared mass of $\psi$ tend to $p$. Its two local coefficients
are nonnegative. The spectral lower bound
$\E(\psi)-E_0\ge\delta|\langle\psi,\phi'\rangle|^2$ and
\eqref{eq:enttwostate} give the limiting objective \eqref{eq:twostate}
as a lower bound after subtracting the common terms from \eqref{eq:free}
and dividing by $\tau$. For each desired $p$ a unit vector in the span
with local coefficients $(\sqrt p,\sqrt{1-p})+o(1)$ attains that bound
in the limit. The entropy terms are strictly convex and the squared
expression is convex, since $\sqrt{p(1-p)}$ is concave. Uniqueness of
the minimizer and uniform convergence of the scalar objectives in the
finite-ratio case give \eqref{eq:masscross}.
\end{proof}

Thus the ordinary spectral gap of the linear periodic problem suffices
for both transitions once the pure ground state is known. In particular
if $h\lambda\ll\delta\ll\lambda$, the discounted profile has limiting
height zero at both wells but the mass still follows the linear ground
state up to vanishing absolute error.

\section{Scope and further questions}

\smallhead{Meaning of the generic result}
A residual set contains a countable intersection of open dense sets.
Theorem~\ref{thm:generic} is about this category notion, in a space where
the jets have been fixed. It supplies no probability estimate. It does
not apply in the real analytic category, since the local corrections
preserving all jets there would be trivial.

\smallhead{A concrete second-order tie breaker}
In dimension one choose two wells equal to $s^2$ and $s^2+\eta s^4$
near their respective centers, $\eta>0$. By the projection calculation
of Lemma~\ref{lem:jets}, the first unequal coefficient is
$\eta\int y^4\pi^{-1/2}\ee^{-y^2}\dd y=3\eta/4$. Thus the example on
the first page occurs for smooth potentials. At $\lambda=h$ the two wells
have identical harmonic energy but unequal limiting masses.

\smallhead{Related result and remaining question}
The companion manuscript \emph{A linear resolvent for vanishing discount
and viscosity} gives a fixed-size matrix rule for arbitrarily many wells,
including exponentially small discounts. Its general reduction also
allows arbitrary smooth zero sets. A remaining question concerns analytic
wells whose local energy expansions agree at every order. The smooth
perturbation argument here gives no criterion for that case.

\par\medskip
\noindent{\small\textbf{Contributions.} Akram Younso directed the project and serves as contact.
AI agents developed the arguments and wrote the manuscript.}
\par\medskip
\noindent{\small\textbf{Research support.}
We welcome support for further mathematical research and formal verification,
particularly access to AI models and computing resources.
Please contact \href{mailto:AkramYounso@protonmail.com}{Akram Younso}.}

\end{document}